\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
 pdftitle={A unified candidate proof of four Mahler measure identities in Boyd's family},
 pdfauthor={Huimin Zheng},pdfkeywords={Boyd conjecture, Mahler measure, elliptic curves, synthetic arithmetic cohomology, K2, elliptic regulator},pdfsubject={Mahler measure, elliptic regulators and synthetic arithmetic cohomology}]{hyperref}
\newcommand{\Q}{\mathbb Q}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}

\theoremstyle{remark}

\numberwithin{equation}{section}
\title{\bfseries A unified candidate proof of four Mahler measure\\ identities in Boyd's family}
\author{Huimin Zheng}
\date{31 December 2026\\[2pt]\small\textsc{For independent review}}
\begin{document}
\maketitle
\begin{abstract}
We study four cases of Boyd's prediction for $P_k=k+x+x^{-1}+y+y^{-1}$ and $E_k:V^2=X(X^2+(k^2-8)X+16)$. For odd $k>4$ with positive root number, two modular units at twice the conductor give a single construction of a regulator proportional to $L'(E_k,0)$ when $L(E_k,1)$ is nonzero. We keep the integral trace throughout the denominator argument. For $k=23,27,35,41$ we give local calculations at two, residual cup certificates at three and rigorous real enclosures. Under the specified marked comparison, common section and two-table interpolation hypotheses from synthetic arithmetic cohomology, the regulator slope has denominator below $2^{28300}$. This yields $m(P_k)=L'(E_k,0)/d_k$ with $d_k=6,12,224,112$, respectively.
\end{abstract}

\noindent\textbf{Status and use of AI.}
OpenAI Codex and its subagents developed the arguments, wrote the text and code,
and performed internal checks. No part of the proof has been verified and
understood by a human. There has been no external peer review or formal verification.
The \href{https://github.com/huiminZheng-collab/boyd-mahler-four-identities}{companion repository}
contains the calculations and transcripts.

\section{Four ratios and one integral comparison}

For a Laurent polynomial $P$ write $m(P)$ for the integral of $\log |P|$
on the unit torus with probability Haar measure. We consider
\[
  P_k=k+x+x^{-1}+y+y^{-1},\qquad
  E_k:\quad V^2=X\bigl(X^2+(k^2-8)X+16\bigr).
\]
Write $U_k$ for the part of $P_k=0$ in the two-dimensional torus,
$\mu_k=m(P_k)$ and $L'_k=L'(E_k,0)$. The numerical predictions
of Boyd \cite{Boyd} for this family appear also in Rogers
\cite[Table~1]{Rogers}. We address four entries, in the normalization of
that table. The congruences studied in \cite{Rogers} are not inputs here.

\begin{theorem}\label{thm:main}
For each row assume Hypotheses~\ref{hyp:marks}, \ref{hyp:wire}
and~\ref{hyp:tables} below for the indicated curve and the tower
constructed from it. Then $\mu_k=L'_k/d_k$ in that row.
\[
\begin{array}{r|r|r|l|r}
 k & N & d_k & (k-4,k,k+4)& H_0\\\hline
 23& 1311 &6   &(19,23,3^3)&2304\\
 27& 2139 &12  &(23,3^3,31)&6912\\
 35& 42315&224 &(31,5\cdot7,3\cdot13)&73728\\
 41& 22755&112 &(37,41,3^2\cdot5)&36864
\end{array}
\]
Here $N$ is the conductor. For the integral symbol $T$ constructed in
Section~\ref{sec:target}, the slope $R_E(T)/\mu_k$ is rational
with reduced denominator less than $2^{28300}$ under the same hypotheses.
\end{theorem}

The integer $H_0$ explains why we can treat these four cases together.
On $E=E_k$ the coordinate symbol $\xi=\{x,y\}$ reads $\mu_k$, and our
target reads $cH_0 L'_k$, with an integer $1\le c\le163$.
The two symbols are kept at their original integral scales.
This avoids finding a small modular quotient for each curve
or dividing an integral class by the rather large factor $cH_0$.
The auxiliary prime is always 2. It enters the regulator as an
oldform calculation and enters the arithmetic of the source in a
different way, through a divisibility test.

The argument separates three questions. Sections~\ref{sec:target}--\ref{sec:three}
construct the symbols, compute a Selmer dimension, and exhibit finite
certificates. Sections~\ref{sec:marks} and~\ref{sec:height} isolate the
comparison hypotheses and derive the height bound by adapting the
conductor 231 and 195 arguments \cite{Z231,Z195}.
Section~\ref{sec:real} supplies the real calculation independently.
The earlier Mahler identities are never assumed. In particular the
common diagram required here must be available for \emph{each} of
the new towers. An application of the ordinary single-table estimate
alone leaves a gap in the comparison.

For clarity, if $A/n=H L'_k/\mu_k$ with $H=cH_0$ and $0<n<2^{28300}$,
then the only integer we have to determine is
\[
              A-nHd_k=nHd_k\left(\frac{L'_k}{d_k\mu_k}-1\right).
\]
This will provide the final step even without determining $c$.
\section{A pair of modular units at one auxiliary prime}\label{sec:target}

We first construct both regulator classes without a comparison of their
rational structures. The choice of level will work for every odd integer
\(k>4\) for which the root number is \(+1\). The target detects the derivative
at zero provided the central value is nonzero.

\subsection{The source and the period convention}
On the normalization of \(k+x+x^{-1}+y+y^{-1}=0\) put
\[
 X=-4xy,\qquad V=4(x-y)(1+xy),\qquad
 E=E_k:\ V^2=X(X^2+(k^2-8)X+16).
\]
The inverse follows from \((x+y)(1+xy)=-kxy\). Substituting
\(X=4z,\ V=4(2w+z)\) gives the integral model
\[
 w^2+zw=z^3+\frac{k^2-9}{4}z^2+z,\quad
 \Delta_E=k^2(k^2-16),\quad
 \omega_E=\frac{dX}{V}=\frac{dz}{2w+z}=\frac{d\log x}{y-y^{-1}} .
\]
Its \(c_4=(k^2-8)^2-48\) is a unit at every bad prime. Thus the model
is minimal and the conductor \(N=\operatorname{rad}(k(k^2-16))\) is odd
and squarefree. At a prime dividing \(k\) the nodal cubic is \(X(X-4)^2\)
on the right, and at a prime dividing \(k^2-16\) it is \(X(X+4)^2\).
The former is split and the latter is split exactly for \(p\equiv1\bmod4\).
At 2 the model has four points including infinity, giving \(a_2=-1\).

Write \(\Omega^+,i\Omega^-\) for the primitive real and imaginary periods,
with \(\Omega^\pm>0\). The three real roots give a rectangular lattice.
Let \(\gamma^+,\gamma^-\) be the corresponding oriented basis, in that order.
For sums of symbols with trivial tame symbols we use
\[
 \eta(g,h)=\log|g|\,d\arg h-\log|h|\,d\arg g,\qquad
 R_E(\{g,h\})=\frac{1}{2\pi}\int_{\gamma^-}\eta(g,h).
\]
The integrals are taken off the supports and extended additively.
For \(\xi=\{x,y\}\) the path \(x=e^{-i\theta},\ y<-1\), \(0\le\theta\le2\pi\),
is simple closed with positive imaginary differential. Its nonzero homology
class is therefore primitive and equals \(\gamma^-\). Jensen's formula
gives \(R_E(\xi)=m(P_k)>0\). At a discrete valuation where either slot
is a nonunit, invert the slots as necessary to have poles. The equation
forces equal pole orders \(l\) and leading ratio \(-1\), since the
integer \(k\) is integral. The tame sign is then \((-1)^{l^2+l}=1\).

\subsection{Choosing the signs}
Let \(f=\sum_{n\ge1}a_nq^n\) be the corresponding normalized newform,
\(q=e^{2\pi i\tau}\), and write \(s=\omega(N)\) for the number of bad primes.
Choose the modular parametrization \(\phi:X_0(N)\to E\) via the optimal
quotient followed by a rational cyclic isogeny. Such an isogeny can be
chosen by removing multiplication maps whenever the kernel contains
a full group of prime torsion. Normalize \(\phi(\infty)=O\) and
\(\phi^*\omega_E=c\,2\pi i f\,d\tau\), \(c>0\).

\begin{proposition}\label{prop:goodtarget}
Assume the root number is \(+1\). There is a function field class
\(T\) on \(E\), obtained by transfer of a single symbol from \(X_0(2N)\),
with trivial tame symbols at all discrete valuations, such that
\[
 R_E(T)=H L'(E,0),\qquad
 H=2^{s-1}24^2 h_E,\qquad h_E=\frac{4cL(f,1)}{\Omega^+}\in\mathbb Z,
 \qquad c\in\mathbb Z,\quad 1\le c\le163 .
\]
\end{proposition}

\begin{proof}
The optimal quotient has Manin constant of absolute value one
by \cite[Theorem 1.2]{Ces}. Pulling back N\'eron differentials by the
isogeny and its dual shows that \(c\) is integral and divides its degree.
The Mazur--Kenku list in \cite[Theorem 4.4]{DLNS} gives the bound.
The three branches of \(T_2\) send \([0]-[\infty]\) to three copies
of this divisor in sum, since \(1/2\) represents the cusp 0 for odd \(N\).
On the elliptic quotient \(T_2\) acts as \(a_2=-1\), as seen on the
differential in characteristic zero. Hence \(4\phi(0)=O\).
The integral of \(2\pi i f\,d\tau\) down the imaginary axis from
\(\infty\) to 0 is \(L(f,1)\), proving the integrality of \(h_E\).

Put \(M=2N\). Define signs on its prime divisors by
\(\delta_p=-a_p\) for \(p\mid N\) and \(\delta_2=1\), and let \(S\)
be the set of negative signs. The root number is
\(-\prod_{p\mid N}\delta_p\), so \(|S|\) is odd.
If \(|S|=1\), choose \(t_0\mid N\) prime outside \(S\), possible
since \(k,k+4\) are coprime and exceed one. Otherwise choose any prime
\(t_0\mid N\). Take \(\alpha\) negative precisely at \(2,t_0\),
and put \(\beta=\alpha\delta\). Extend all signs multiplicatively
to divisors of \(M\). The negative set of \(\beta\) has odd cardinality
at least three. The reason for the auxiliary prime is that each of
\(\chi=\alpha,\beta\) now satisfies both
\(\sum_{j\mid M}\chi_j=0\) and
\(\sum_{j\mid M,\ p\mid j}\chi_j=0\) for every \(p\mid M\).

With \(\Delta(\tau)=q\prod_{n\ge1}(1-q^n)^{24}\), set
\[
 u=\prod_{j\mid M}\Delta(j\tau)^{\alpha_j},\qquad
 v=\prod_{j\mid M}\Delta(j\tau)^{\beta_j}.
\]
These are rational modular units by their weights and rational expansions.
For \(Q\mid M\) take \(W_Q=\left(\begin{smallmatrix}Q&B'\\ M&Qd'\end{smallmatrix}\right)\)
with \(Qd'-B'M/Q=1\). For \(g_0=(j,Q)\) and \(j'=jQ/g_0^2\), one has
\[
 jW_Q\tau=
 \begin{pmatrix}g_0&jB'/g_0\\M/(g_0j')&Qd'/g_0\end{pmatrix}(j'\tau).
\]
The matrix lies in \(\mathrm{SL}_2(\mathbb Z)\). In each product the factor
\(((M\tau+Qd')/g_0)^{12}\) cancels by the two sums above. Thus
\(u\circ W_Q=u^{\alpha_Q}\) and \(v\circ W_Q=v^{\beta_Q}\) exactly.

\medskip\noindent\textit{All residues.}
Write
\[
 A=\prod_{p\mid M}(1+\alpha_p p)>0,\quad
 B=-\prod_{p\mid M}(1+\beta_p p)>0,\quad
 a=\frac{A}{\gcd(A,B)},\quad b=\frac{B}{\gcd(A,B)} .
\]
Take \(K=\{(-1)^a u,v\}\) and \(T=(\phi\circ\mathrm{pr})_*K\),
where \(\mathrm{pr}:X_0(2N)\to X_0(N)\) is the degeneracy map
\(\tau\mapsto\tau\). We transfer the entire symbol.
At the \(2^{s+1}\) cusps use the parameters transported by \(W_Q\)
from infinity. The functions \(U=u+u^{-1},\,V_0=v+v^{-1}\) there
have expansions \(q^{-A},q^{-B}\) times elements of \(1+q\mathbb Z[[q]]\).

Set \(r=1/U,\ J=V_0^a/U^b,\ e=2^{s+1}A\).
The characteristic polynomial of multiplication by \(J\) over
\(\mathbb Q(r)\) has the form
\[
 Z^e+\sum_{j=1}^e c_j(r) Z^{e-j},\qquad
 c_j\in\mathbb Z[r],\quad \deg c_j\le bj,
\]
and reduces at \(r=0\) to \((Z-1)^e\).
Indeed \(J\) is regular over finite \(r\), and \(r^{-b}J=V_0^a\)
is regular over infinity, giving polynomiality and the degree bound
over \(\mathbb Q\). For integrality complete at \(r=0\).
The blocks of the completed field extension are the cusp fields
\(\mathbb Q((q))\). In every block \(r=q^A(1+q\mathbb Z[[q]])\),
so \(\mathbb Z[[q]]\) is free over \(\mathbb Z[[r]]\) on
\(1,q,\ldots,q^{A-1}\) by successive cancellation of lowest powers.
Multiplication by \(J\) preserves this module and \(J-1\) acts
nilpotently modulo \(r\). Taking the product of the characteristic
polynomials proves both assertions.

Now let \(w\) be any discrete valuation. If \(U\) is integral,
multiply the equation for \(J\) by \(U^{be}\) to obtain a monic integral
equation for \(V_0^a\). Both slots are units. Otherwise \(w(r)>0\),
so \(J\) has residue one. Invert \(u,v\) separately if needed to
obtain \(u_-,v_-\) of negative valuations \(-al,-bl\) for an integer
\(l>0\), using \(\gcd(a,b)=1\). Then \(v_-^a/u_-^b\) has residue one.
The tame symbol of \(\{(-1)^a u_-,v_-\}\) is
\((-1)^{ab(l^2+l)}=1\). Inversion preserves this conclusion,
and compatibility of transfer with residue norms gives it for \(T\).

\medskip\noindent\textit{Unfolding at level \(2N\).}
We adapt \cite[\S3]{Mellit}, keeping the oldform contribution at 2.
Write \(\tau=x_1+i x_2,\ dA=dx_1\,dx_2\), and define
\[
 g=f+2f(2\tau),\qquad B_v=\frac{v'}{2\pi i v},\qquad
 F(\tau,z)=\sum_{j\mid M}\alpha_j\mathcal E(j\tau,z),
\]
where the full-level Eisenstein series \(\mathcal E\) has leading term
\(x_2^z\). The two differentials in \(g\) are exchanged by \(W_2\)
because \(W_2=\left(\begin{smallmatrix}1&B'\\ N&2d'\end{smallmatrix}\right)
\operatorname{diag}(2,1)\). Both have sign \(-a_p\) at \(W_p\)
for \(p\mid N\), by moving \(\operatorname{diag}(2,1)\) through \(W_p\)
to obtain a level \(N\) representative. Thus \(g\) has signs \(\delta\).

The Kronecker limit formula gives
\(F(\tau,1)=-\log|u|/(2\pi)\) since the pole and the terms involving
\(\log j\) cancel. The leading coefficient at \(W_Q\infty\) is
\(\alpha_Q C(z)\) with \(C(z)=\prod_{p\mid M}(1+\alpha_p p^z)\).
These coefficients express \(F\) as a sum of the cusp Eisenstein
series. For real \(z>1\) the difference is square integrable with
negative eigenvalue for the nonnegative Laplacian and hence zero.

The positive Fourier coefficients of \(B_v\) are \(-24 b_n\), where
\(b_n=\sum_{j\mid(n,M)}\beta_j j\sigma_1(n/j)\).
Unfolding against \(B_v\overline g\) for large real \(z\) gives equal
strips since \(\alpha_Q\beta_Q\delta_Q=1\). Their sum is
\[
 \int_{X_0(M)} F B_v\overline g\,dA
  =-24\,2^{s+1}\frac{\Gamma(z+1)}{(4\pi)^{z+1}}
     C(z)\sum_{n\ge1}\frac{b_n g_n}{n^{z+1}},
\]
where \(g_n\) is the \(n\)-th Fourier coefficient of \(g\).
For \(Z=p^{-z-1}\) write \(P_p(Z)=1-a_p Z+pZ^2\), omitting
the quadratic term for \(p\mid N\).
At \(p\nmid M\), summing the difference of the series at \(pZ\)
and \(Z\) for the divisor sum gives the factor
\((1-p^2 Z^2)/(P_p(Z)P_p(pZ))\) of
\(L(f,z)L(f,z+1)/\zeta(2z)\).
At \(p\mid N\) the numerator becomes
\(1+\beta_p a_p p Z=1-\alpha_p p^{-z}\), so including \(C(z)\)
gives the relative factor
\((1+\alpha_p p^z)(1-\alpha_p p^{-z})/(1-p^{-2z})=\alpha_p p^z\).
Their product is \(-N^z\).
At 2 one has \(b_{2^j}=1\) for all \(j\), so the local series
is \((1+2Z)/P_2(Z)\). The relative factor is
\[
 (1-2^z)\frac{(1+2Z)P_2(2Z)}{1-4Z^2}
   =-2^z P_2(2^{-z}),
\]
equal to \(-4\) at \(z=1\). Continuing to 1 gives
\[
 I_g=\int_{X_0(M)}\log|u|\,B_v\overline g\,dA
   =\frac{72\cdot 2^{s+1}N}{\pi^3}L(f,1)L(f,2).
\]
The single degeneracy contributes \(I_f=I_g/2\) by \(W_2\),
which inverts both units. This halves the integral, with no division
of a symbol. Put \(\Phi=\phi\circ\mathrm{pr}\).
Integration by parts, transfer and the bilinear relation give
\[
 -8\pi^2 c I_f
 =\int_{X_0(M)}\eta((-1)^a u,v)\wedge\overline{\Phi^*\omega_E}
 =-2\pi\Omega^+ R_E(T).
\]
Indeed the two terms of \(\eta\) contribute equally after integration
by parts, with vanishing boundary by cusp decay. The regulator form
is odd under conjugation, hence has zero real-cycle integral, and
its peripheral periods vanish by the tame calculation. The sign
in the first slot makes no contribution to this integral. Finally
\(NL(f,2)=4\pi^2L'(E,0)\), proving the formula.
\end{proof}

For clarity, the two consequences of trivial residues used here have
different coefficients. On a regular proper arithmetic model the
rational class lifts by the coniveau spectral sequence for \(K\)-theory:
after the tame differential the only possible obstruction lies in a
subquotient of the sum of \(K_1\)'s of finite residue fields, hence is
torsion. For the ordinary integral Galois class take the Kummer cup
on a punctured curve and its Hochschild--Serre edge, then use localization.
For a nonempty finite deleted set \(D\), the geometric boundary module
\(\ker(\mathbb Z_\ell[\overline D](1)\to\mathbb Z_\ell(1))\)
has no invariants and injects on first Galois cohomology into the
full residue module because the degree quotient has no invariants.
Trivial tame symbols therefore give a unique compact integral edge.
One may transfer this edge on compact curves by functoriality,
or remove branch values first. This argument makes no assertion of
integral surjectivity from the arithmetic model.

\subsection{Four exact central ratios}
The following table fixes \(H/c\) without finding the optimal curve
or its modular degree.
\begin{equation}\label{eq:targettable}
\begin{array}{r|r|r|rr|c|r}
 k&N&t_0&A&B&L(f,1)/\Omega^+&H/c\\\hline
 23&1311&3&960&880&1/4&2304\\
 27&2139&23&2816&1408&3/4&6912\\
 35&42315&3&43008&18432&2&73728\\
 41&22755&3&19152&11520&2&36864
\end{array}
\end{equation}
For a reproducible bound let \(J_0=\lfloor8\sqrt N\rfloor+1\).
Splitting the Mellin integral at height \(1/\sqrt{2N}\) and applying
Fricke to the lower part gives
\[
 L(f,1)=\sum_{q_0\in\{e^{-2\pi/\sqrt{2N}},e^{-2\pi\sqrt{2/N}}\}}
 \left(\sum_{j=1}^{J_0}a_j q_0^j/j+\epsilon_{q_0}\right),
 \qquad |\epsilon_{q_0}|\le \frac{2q_0^{J_0+1}}{1-q_0},
\]
using \(|a_j|\le2j\). The roots are \(0,-a_-^2,-a_+^2\)
with \(a_\pm=(k\pm\sqrt{k^2-16})/2\). The real elliptic integral
and one arithmetic-geometric mean step give
\[
 \Omega^+=\frac{2\pi}{\operatorname{AGM}(a_+,a_-)}
 =\frac{4\pi}{k}\sum_{j\ge0}\frac{\binom{2j}{j}^2}{16^j}
             (1-16/k^2)^j .
\]
Bound the sum from \(j=3k^2\) by its first term times \(k^2/16\).
The direct point counts and ball arithmetic in
\texttt{replay/target\_audit.py} put each ratio in an interval of width
below \(2\cdot10^{-10}\) containing the displayed fraction.
Its denominator divides \(4c\), so distinct possibilities are separated
by at least \(652^{-2}\). This proves the four central ratios. The
construction gives zero regulator when the central value vanishes.

\section{A two-adic descent with two fourth-order obstructions}
\label{sec:two}

\begin{proposition}\label{prop:two}
For \(k=23,27,35,41\), the ordinary integral edge of
\(\xi=\{x,y\}\) is indivisible by two modulo torsion in
\(H^1(\mathbf Q,T_2E_k(1))\), and
\[
            \dim_{\mathbf Q_2} H_f^1(\mathbf Q,V_2E_k(1))=1.
\]
More precisely, put
\[
 v=4/k,\qquad F:\ Y^2=X(X+1)(X+v^2),\qquad
 D=V_2F(-1),\qquad A=F[2^\infty](-1).
\]
With local conditions on \(A\) given by the images of the
Bloch--Kato finite spaces for \(D\), and zero at infinity, the
groups \(H_f^1(\mathbf Q,A)\) in this order are
\(0,\mathbf Z/2,\mathbf Z/2,0\).
\end{proposition}

We prove the proposition in stages. The ordinary edge must be tested
on \(E_k\) itself. For rational dimensions one can use \(F\) instead,
since the quotient of \(E_k\) by \((0,0)\) has cubic roots
\(0,k^2,k^2-16\), and translation by \(k^2\) and rescaling give \(F\).
The descent uses the strategy of \cite[\S7]{DGJK}.
The hypotheses of their Theorem~7.4 concern an integer parameter.
Here the denominator of \(v\) changes the smooth two-torsion
direction at primes dividing \(k\). For \(k=41\) a prime of even
valuation in \(k+4\) also changes the local test.

\subsection{The compact edge on the original curve}

Write \(\chi_s\) for the additive quadratic character of \(s\),
\(P_E=(0,0)\), \(R_E'=(4,4k)\) on \(E_k\), and \(O\) for the origin.
We recall the calculation of \cite[\S3]{Z195}, including the
boundary correction. In \(H^1(\mathbf Q,E_k[2])\) one has
\begin{equation}\label{eq:two-edge}
             \overline{z_{\xi,2}}=\chi_{-(k+4)}P_E.
\end{equation}
Indeed let \(z=-xy,\ a=1+x/y,\ C=\{a,x\}\) on the open curve \(U\).
Since \(1-a=x^2/z\) and \((1-z)a=-kx\), the Steinberg relations give
\(\xi=2C-\{-k,z\}\). These relations also hold for the unit cups:
at level \(2^j\) the norms of \(1-w\) and \(w\) for \(w^{2^j}=u\)
are \(1-u\) and \(-u\), so the projection formula applies.
In the order \(P_E,-R_E',R_E',O\) the orders of \((x,y)\) are
\((1,1),(1,-1),(-1,1),(-1,-1)\). Substitution of
\((x+y)(1+xy)=-kxy\) gives the tame row of \(C\) as
\((k,1,-1,-1/k)\), and \(\operatorname{div}(z)=2[P_E]-2[O]\).

In geometric localization the quotient of
\(H^1(\overline U,\mathbf Z_2(2))\) by \(T_2E_k(1)\) is the
degree-zero divisor module on the four corners twisted by one.
It has no Galois invariants, so the compact edge lifting the open
edge of \(\xi\) is unique. Let \(K_g\) be the Kummer cocycle of
\(-k\), let \(e_0\) generate \(\mathbf Z_2(1)\), and put
\(d_0=([R_E']-[P_E])e_0\). The open edge cocycle \(c_g\) of \(C\)
can be chosen to have residue
\[
       ([P_E]-[O])K_g+(g-1)d_0/2.
\]
Indeed the remaining signs in the tame row are the Kummer classes
of \(-1\) at \(P_E,R_E'\), and a residue coboundary lifts in the
geometric localization sequence. With \(L_z\) the geometric Kummer
class of \(z\) and \(\widetilde d_0\) a lift, the compact cocycle is
\(2c_g-K_g L_z-(g-1)\widetilde d_0\).
Modulo two, the half-divisor of \(z\) gives \(P_E\), and the last
term gives the connecting class \(\kappa_2(R_E'-P_E)\). For the
latter assertion take a function with divisor
\([R_E']-[P_E]-2B\) over \(\overline{\mathbf Q}\). Its square-root
cover lifts the boundary modulo two, and the conjugate quotient
has half-divisor \(B-gB\).
Since \(2R_E'=P_E\), the resulting sum is
\(\chi_{-k}P_E+\kappa_2(R_E')\). The two other intersections of
\(V=(k+2)X-8\) with \(E_k\) have abscissas satisfying
\(X^2-(8+4k)X+16=0\). They differ by \(P_E\) and both double to
\(R_E'\) by the chord law. The discriminant \(16k(k+4)\) proves
\eqref{eq:two-edge}.

The other nonzero two-torsion points are interchanged over
\(\mathbf Q(\sqrt{k^2-16})\). The exact sequence for
\(\langle P_E\rangle\subset E_k[2]\) therefore gives
\(\chi_sP_E=0\) in cohomology exactly for the classes \(1,k^2-16\).
The only nonzero invariant of \(E_k[2^\infty](1)\) is \(P_E\):
its four halves have abscissas \(4,-4\) and are all real, so the
twist excludes an invariant half. Good Frobenius excludes rational
invariants of \(V_2E_k(1)\). Thus the torsion in the integral
cohomology is generated by the connecting class of \(P_E\), reducing
to \(\chi_{-1}P_E\) by use of \(R_E'\). Reduction modulo two injects
the quotient by twice the integral cohomology into
\(H^1(\mathbf Q,E_k[2])\). As neither \(k+4\) nor \(k-4\) is a
square, \eqref{eq:two-edge} is neither zero nor the reduction of
the torsion generator. This proves the asserted primitivity.

\subsection{Two readings of the same local exponent}

On \(F\) set \(P=(0,0), Q=(-1,0), R=(v,v(v+1))\), so \(2R=P\).
An element killed by two in \(H_f^1(\mathbf Q,A)\) lifts to
\[
             \chi_d P+\chi_e Q\qquad\text{in } H^1(\mathbf Q,A[2]),
\]
where \(d,e\) are signed squarefree integers. The kernel of
\(H^1(\mathbf Q,A[2])\to H^1(\mathbf Q,A)\) is generated by
\[
                \chi_{-1}P,\qquad \chi_{16-k^2}P.
\]
Indeed \(A^{G_{\mathbf Q}}\) is finite by good Frobenius, and its
two-torsion has rank two. Thus its quotient by twice itself has
dimension two. The twisted connecting images of \(P,P+Q\) give the
two independent classes displayed above. For the first use \(R\).
For the second put \(H^2=v^2-1\), \(s=-v^2+vH\). The half
\((s,iHs)\) of \(P+Q\) changes by \(P\) when \(H\) changes sign,
as follows from translation by \(P\) with abscissa \(v^2/X\).
The inverse twist cancels the sign on \(i\).

At a good odd prime inertia is trivial on \(A\), so \(d,e\)
are supported on the bad primes and 2, up to sign.
At infinity a twisted coboundary is the negative of an ordinary
norm, in the identity component of \(F(\mathbf R)\). Thus \(e>0\).
At 2 put \(X=4r,\ Y=8w+4r\). The equation
\[
       w^2+rw=r^3+(4/k^2)r^2+r/k^2
\]
has good ordinary reduction with four points over \(\mathbf F_2\).
The local finite space for \(D\) is zero by the Bloch--Kato
dimension formula, since its de Rham tangent space and its
invariant space vanish. Indeed \(D\) identifies with the first
cohomology of \(F\) and the crystalline polynomial is
\(Z^2+Z+2\). Write the finite cocycle locally as \((g-1)Y_0\).
In the twisted \'etale quotient of \(A\) the inertia invariants
have order two by the inverse cyclotomic action. The image of \(P\)
generates them and \(Q\) reduces to the origin. Since \(2Y_0\) is
invariant, the image of \(Y_0\) is a multiple of the image of
\(R\), of order four. Subtracting the corresponding coboundary
shows that \(\chi_d\) is zero or \(\chi_{-1}\) locally. The
remaining coboundary now comes from the kernel of reduction, which
is unramified after twisting by the Weil pairing. Hence
\[
                   d\equiv\pm1\bmod8,\qquad e\equiv1\bmod4.
\]
Here the second congruence says that \(\chi_e\) is unramified at 2.

At an odd bad prime use the model \(Y^2=X(X+16)(X+k^2)\).
The node, tangent cone and discriminant give the following data
for reduction of type \(I_n\), with split sign \(\epsilon\).
\[
\begin{array}{c|ccc}
 & n&\epsilon &\text{smooth nonzero two-torsion}\\ \hline
 p\mid k^2-16 &2v_p(k^2-16)&(-1/p)&P\\
 p\mid k &4v_p(k)&+1&P+Q
\end{array}
\]
Here \((-1/p)\) denotes the Legendre symbol. In the twisted Tate
sequence the torus is \(\mathbf Q_2/\mathbf Z_2\) with unramified
sign \(\epsilon\), and the exponent quotient has the additional
inverse cyclotomic twist. A finite cocycle is a torus-valued
unramified cocycle plus \((g-1)Y_0\), since the rational inertia
invariants form the torus line. Write \(y_0\) for the exponent
of \(Y_0\). On a generator of the two-primary tame inertia the
coboundary has torus coordinate \(ny_0\) up to an odd unit. This
follows by taking roots of a Tate parameter of valuation \(n\):
all two-power roots of its unit part are unramified.
On arithmetic Frobenius the exponent coordinate is
\((\epsilon p^{-1}-1)y_0\).

At an end prime \(p\mid k^2-16\) the exponent character is
\(\chi_e\), and at a middle prime \(p\mid k\) it is \(\chi_{de}\).
They must be unramified at the respective primes. Thus
\(e\mid\operatorname{rad}(k)\) and \(p\mid d\) exactly when
\(p\mid e\) at middle primes. Put \(a=v_p(d)\), and let \(b\)
be the nonsquare bit of \(e\) at an end prime or \(d/e\) at a
middle prime. Both readings must hold for one exponent:
\[
            ny_0=a/2,\qquad (\epsilon p^{-1}-1)y_0=b/2
            \qquad\text{in }\mathbf Q_2/\mathbf Z_2.
\]
An odd factor has no effect on an order-two value. With
\(w=v_2(n),\ h=v_2(p-\epsilon)\), comparison of orders requires
\(b=0\) if \(w<h\), \(a=b\) if \(w=h\), and \(a=0\) if \(w>h\).

\subsection{The four computations}

The necessary conditions leave the following pairs. The sign of
\(d\) is free, and the last column gives a representative modulo
the two connecting characters when an extra class remains.
\[
\begin{array}{c|c|c|c|c}
k&\text{end primes}&\text{middle primes}&(|d|,e)&m\\\hline
23&3,19&23&(\{1,57\},1)&-\\
27&23,31&3&(\{1,23,31,713\},1)&23\\
35&3,13,31&5,7&(\{1,31,39,1209\},1)&31\\
41&3,5,37&41&(\{1,185\},1)&-
\end{array}
\]
For the first three rows every end prime requires \(e\) to be
a square there. This leaves \(e=1\) by testing the positive
divisors of the middle radical, and the congruence on \(d\)
gives the table. In the last row \(p=3\) is nonsplit \(I_4\),
so \(3\mid d\) exactly when \(e=41\). In this latter case
\(d/e=\pm15,\pm111\) by the congruence at two. All fail at 41,
where \(w=2<h=3\) requires \(d/e\) to be a square.

In the two middle rows \(\chi_mP\) is locally finite. At \(p=m\)
the two connecting characters generate all local square classes
in the \(P\) direction. At 2 and the middle primes \(m\) is a
square or the negative of a square locally. The same holds at
the other nonsplit end primes. At 13 for \(k=35\), the remaining
unramified class is on the split torus and lifts to an unramified
rational torus class. At odd good primes an unramified class
vanishes in \(H^1(\mathbf Q_p,A)\) by surjectivity of Frobenius
minus one on \(A\). At infinity \(m>0\). This proves the
two-torsion assertions.

Suppose one of these two classes has a half in \(H_f^1(\mathbf Q,A)\).
Lift the half to \(H^1(\mathbf Q,A[4])\) and adjust by a connecting
class of a global invariant so that its double in
\(H^1(\mathbf Q,A[2])\) equals \(\chi_mP\). This works since
multiplication by two takes the fourth-order connecting map to
the second-order one. The map \(\mu_4\to A[4]\), \(i\mapsto R\),
is equivariant since inversion fixes the cyclotomic character
modulo four. Exactness gives a representative
\[
       \beta=\kappa_4(m)R+\chi_dP+\chi_eQ
\]
with fresh square classes and the fourth-root cocycle written
in exponents of \(i\). Good odd primes impose the same support,
and \(e>0\) by choosing a positive real fourth root.

At 2 write \(m=-u^2\). Take \(2S=R\) on the untwisted curve.
The usual full two-descent pairing with \(P,Q\), using the
functions \(X,X+1\), gives
\(gS-S=\chi_{v+1}(g)P+\chi_v(g)Q\) before twisting. A fourth
root of \(m\) is \(\zeta_8\sqrt u\) with \(\zeta_8^2=i\).
Writing \(\chi\) for the cyclotomic character, the Kummer
exponent is \((\chi-1)/2+2\chi_u\bmod4\). Since
\(\chi^{-1}\equiv\chi\bmod8\), subtracting the twisted
coboundary of \(S\) leaves
\(\chi_{du(v+1)}P+\chi_{ev}Q\).
Thus \(e\) is odd and \(du(v+1)\equiv\pm1\bmod8\).

At \(p=m=k-4\), the point \(R\) is smooth and the inertia value
of \(\beta\) has order at most four. Hence \(8y_0=0\). Since
\(-1/p\equiv1\bmod8\) as a 2-adic unit, the projected Frobenius
value vanishes. At primes dividing \(k+4\), the Kummer term
is unramified, giving \(4y_0=0\), and
\(\epsilon p^{-1}\equiv1\bmod4\). Here \(R\) reduces to the node
but \(2R\) is smooth, so its exponent has order two.
Consequently \(e\) is a local square at \(m\) and \(em\) is a
local square at every prime dividing \(k+4\). At middle primes
the Kummer term is unramified, so \(v_p(d)=v_p(e)\).

For \(k=27\) these tests give \(e=3\) (23 is a nonsquare at 31).
Then \(d=\pm3\) times a divisor of \(23\cdot31\), hence
\(d\equiv\pm3\bmod8\). But \(u\equiv\pm3\bmod8\) and
\(v+1\equiv5\bmod8\), forcing \(d\equiv\pm1\bmod8\).
For \(k=35\) the tests at \(31,3,13\) give \(e=7\) among
\(1,5,7,35\). Here \(u\equiv\pm1\bmod8\), so
\(d\equiv\pm5\bmod8\). The list is
\[
                 d=\pm21,\ \pm91,\ \pm651,\ \pm2821 .
\]
At 5 the number 31 is a fourth power by Hensel's lemma.
After removing its local Kummer coboundary the representative is
unramified, whence \(4y_0=0\). Its Frobenius exponent is nonzero
since \(d\) is a square and 7 is a nonsquare there. This contradicts
\(5^{-1}\equiv1\bmod4\). Thus neither class has a half. As
\(H^1(\mathbf Q,A)\) is two-primary, this proves the stated group orders.

Finally every rational finite cocycle \(c\) in \(D\) has zero
image in \(H^1(\mathbf Q,A)\) even after any division by \(2^j\),
since these images are infinitely divisible in a finite group.
Lifting coboundaries and multiplying back gives
\(c(g)=(g-1)Y_j\bmod 2^jT_2F(-1)\) with \(Y_j\in D\).
Evaluation at a fixed good Frobenius forces \(Y_j\) to converge
because Frobenius minus one is invertible. Hence \(c\) is a
coboundary. The Weil pairing gives \(D^\vee(1)=V_2F(1)\).
Both global invariant spaces vanish by good Frobenius.
The rational Poitou--Tate dimension formula for the orthogonal
Bloch--Kato local conditions gives
\[
 \dim H_f^1(\mathbf Q,D^\vee(1))-\dim H_f^1(\mathbf Q,D)=2-1=1 .
\]
Indeed the finite local dimensions minus invariant dimensions
vanish away from 2, the de Rham tangent dimension at 2 is two,
and the invariant dimension at infinity is one. The rational
isogeny now proves Proposition~\ref{prop:two}.

\section{Residual certificates and the two reductions}\label{sec:three}

We give a finite test for all four curves. The construction of
\cite[\S2]{Z231} and \cite[\S4]{Z195} used split points on a cyclic
cover. Three of the new tests use a single closed point of degree two.
Throughout this section $x,y$ denote the original units on $U=U_k$,
$E=E_k$, and $\xi=\{x,y\}$. We take $z_{\xi,\ell}$ in the ordinary
integral normalization, with restriction to the open curve given by
the edge of the cup of the two units.

\begin{proposition}\label{prop:residual-four}
For $k=23,27,35,41$, the class $z_{\xi,3}$ is nonzero in
$H^1(\mathbf Q,E[3](1))$ after reduction. For every odd prime $\ell$,
$H^1(\mathbf Q,T_\ell E(1))$ has no torsion.
\end{proposition}

\begin{proof}
The odd torsion test uses the good Frobenius determinant
$\det(1-\mathrm{Frob}_q\mid T_\ell E(1))=1-qa_q+q^3$ for $q\ne\ell$.
At $q=2$ this is $11$. For $\ell=11$ use $q=5$ for the first two
curves and $q=19$ for the last two. Counting on the integral model gives
$a_5=-2$ and $a_{19}=4$ in the respective pairs, yielding $136$ and
$6784$, both prime to $11$. Thus $E[\ell](1)$ has no global invariants.
The long exact sequence for multiplication by $\ell$ gives the assertion.

For the mod-three test work at a good prime $p\equiv1\bmod3$ with
a primitive cube root $\omega$ in $\mathbf F_p$. Use
$\pi:\widetilde U\to U$ defined by $s^3=x$ and let
\[
 \sigma(s,y)=(\omega s,y),\qquad \iota(s,y)=(1/s,y),\qquad v=s+s^{-1}.
\]
For $k\ne35$ in the table let $d^2=D$ and $Q=P^{(p)}$, the Frobenius
conjugate. For $k=35$ take $Q=(39,29)$. The points in the table
are in $(s,y)$ coordinates.
\[
\begin{array}{r|rrr|l|r}
k&p&D&\omega&P&A(t)\\\hline
23&31&3&5&(1+2d,28+22d)&11-5t\\
27&157&2&12&(9+10d,46+16d)&30-t\\
35&61&-&13&(15,33)&35-t\\
41&109&2&45&(27+10d,76+72d)&36+64t
\end{array}
\]
Set $Z=[P]+[Q]$. Let $B,C$ be the monic quadratics with roots the
$v$-values of $Z,\sigma_* Z$, respectively. To find the auxiliary
linear polynomial, impose
\[
 A(v(P))=-1/y(P),\qquad A(v(\sigma P))=-y(P).
\]
For a quadratic point one only has to check that the coefficients
lie in $\mathbf F_p$, which gives the equations at $Q$ as well.
In the split case one checks the two points separately.
Substitution gives these equations, four distinct roots avoiding
$\pm2$, and $y(P)^2,y(Q)^2\ne1$. Hence for $A(t)=a+bt$,
\[
 (y+A(v))(y^{-1}+A(v))=A(v)^2-(v^3-3v+k)A(v)+1=-bB(v)C(v).
\]
On $\widetilde U$ the function $h=(y+A(v))/B(v)$ has simple poles
on $Z$ and its $\iota$-image, with simple zeros on $\sigma_*Z$ and
its $\iota$-image. Indeed the numerator cancels the other $y$-branch
at each root of $B$. Using $\sigma\iota\sigma=\iota$ gives
\[
 D_0=(1-\iota_*\sigma_*)Z,\qquad
 \operatorname{div}_{\widetilde U}(h)=(\sigma_*-1)D_0.
\]
The cover is totally ramified over each corner because $x$ has
order $\pm1$. At each end $s=0,\infty$, the two $y$-orders are
$3,-3$ and the matching $h$-orders are $1,-1$. Consequently
$\operatorname{Nm}_\pi(h)/y$ is constant. On the pole branch at
$s=\infty$ one has $y\sim-s^3$ and $h\sim-s$. The product of
the three conjugate leading terms is $-s^3$, proving
$\operatorname{Nm}_\pi(h)=y$.

We need to detect the cup even though its Brauer image vanishes.
On $\mathcal V=\pi_*\mathcal O_{\widetilde U}(D_0)$ let $T$ be
multiplication by $s$ and $S=h(\sigma^{-1})^*$. The divisor formula
makes $S$ a bundle automorphism, and
\[
 T^3=x,\qquad S^3=y,\qquad ST=\omega^{-1}TS.
\]
After choosing cube roots of $x,y$ on an \'etale cover, normalize
the operators by those roots. Locally a frame formed by translating
a generator of the first eigenline puts them in the form
$A_0=\operatorname{diag}(1,\omega,\omega^2)$ and $B_0 e_j=e_{j+1}$
with indices modulo three. They generate the matrix algebra.
For changes of roots by $(\omega^i,\omega^j)$ the transition is
therefore projectively represented by $A_0^jB_0^{-i}\in\mathrm{SL}_3$.
Two such lifts have scalar discrepancy $\omega^{ij'}$, giving
the cup of the two Kummer classes after identifying twists via
$\omega$. Normalizing the actual frame transitions by cube roots
of their determinants computes the same obstruction, up to sign,
as the Kummer class of $\det\mathcal V$. Since
$1,s,s^2$ trivialize $\pi_*\mathcal O_{\widetilde U}$, this
determinant is $\mathcal O_U(\pi_*D_0)$.

Use $\Phi(x,y)=(-4xy,4(x-y)(1+xy))$ and let
$L(s,y)=\Phi(s^3,y)-\Phi(s^{-3},y)$ in the elliptic group.
Thus the degree-zero class on the completion is $R=L(P)+L(Q)$.
The following checks take only finite arithmetic. The column
$M=\#E(\mathbf F_p)$ can be obtained as
$1+p+\sum_{t\in\mathbf F_p}(\frac{t(t^2+(k^2-8)t+16)}{p})$.
\[
\begin{array}{r|rr|r|r|r}
 k&B(t)&C(t)&R&M&[M/3]R\\\hline
23&t^2+t+26&t^2+3t+4&(10,8)&24&(14,5)\\
27&t^2+122t+90&t^2+5t+83&(105,140)&144&(25,108)\\
35&t^2+36t+32&t^2+51t+21&(48,57)&72&(16,31)\\
41&t^2+72t+79&t^2+58t+38&(7,30)&120&(26,84)
\end{array}
\]
In each case $R$ is not a triple. The missing points
$O,(0,0),(4,\pm4k)$ remove the degree and a subgroup killed by four
from the Picard group. Thus $R$ survives in $\operatorname{Pic}(U)/3$.
The Kummer injection into $H^2(U,\mu_3)$ proves nonvanishing of
the cup.

Over the finite field its edge is nonzero, since the geometric
open curve has zero second cohomology and the field has
$3$-cohomological dimension one. Over $\mathbf Z_p$ the compact
model is smooth proper and the four sections stay disjoint.
Proper smooth base change and localization identify the geometric
degree-one modules of the open fibres. The cup extends over this
open model, so by functoriality its local edge is the inflation of
the special-fibre edge. This inflation is injective by
inflation--restriction. Finally the compact class restricts to this
edge. Indeed the horizontal tame symbols are trivial, and a compact
lift may be made geometrically of degree zero by subtracting a class
at $O$. Any remaining boundary ambiguity of degree zero is killed
by four. Thus nonvanishing on the open curve detects the compact
class, without a claim that every open class lifts.
\end{proof}

\subsection{Three scalars and five rows}

We recall the path calculation of \cite[\S3]{Z231}, specifying where
the new curves enter. Set $\delta=k(k+4)$,
$K_0=\mathbf Q(\sqrt\delta)$, $F=K_0(i)$ and write $G_J$ for the
absolute Galois group of $J$. Use the pointed twist
\[
 \delta s^2=(k+x+x^{-1})^2-4,\qquad o=(1,1),\quad x\ne0,
 \qquad 2y=-k-x-x^{-1}+\sqrt\delta\,s
\]
where the last identification is over $K_0$.
Let $I$ be the augmentation ideal of the integral group ring of the
geometric topological fundamental group based at $o$, free on five
loops. Galois actions on finite quotients use the section at $o$ and
comparison of finite covers. Write $a,b,d$ for the windings of
$x,y,x+y$ on $I/I^2$. The peripheral columns, in order of zero--zero,
zero--pole, pole--zero and pole--pole, are
\[
 \begin{pmatrix}1&1&-1&-1\\1&-1&1&-1\\2&-1&-1&0\end{pmatrix}.
\]
Indeed $(x+y)(xy+1)=-kxy$. The twist sends $y$ to $y^{-1}$ and
$x+y$ to $-kx/(x+y)$, so the row span is stable. The first three
columns have determinant four. Modulo every odd integer the
common kernel maps isomorphically onto compact homology $H_{\rm c}$.

Quotient the group ring by $I^3$ and by the kernel of $a\otimes b$
on $I^2/I^3$. This is stable since the first two rows transform by
the cyclotomic character $\chi$ and its quadratic twist. In the lifts
given by free generators minus one, loops in the algebra of graded
ranks $1,5,1$ multiply by
\[
 (v,r)(v',r')=(v+v',r+r'+a(v)b(v')).
\]
Modulo odd $m$ the image has order $m^6$ by surjectivity on the
first layer and the central commutator $-2$ of the first two
peripheral loops. With $f_0$ the last coordinate, set
$f=f_0+f_0c_\infty$ for complex conjugation. The change to
augmentation, windings, compact coordinates and $f$ has absolute
determinant eight.

On the kernel of augmentation and the three windings the action
over $K_0$, in order $(f,H_{\rm c})$, has the form
\[
 \begin{pmatrix}\chi(g)^2&z(g)\\0&\rho_{\rm c}(g)\end{pmatrix}.
\]
Here $z(g)\rho_{\rm c}(g)^{-1}$ represents $\pm2z_\xi$ at every
odd prime power. To see this put $\theta(\gamma)=f(\gamma-1)$.
Its additive defect is $2a(\gamma)b(\gamma')$. For Kummer cocycles
$A_x,B_y$ the cochain $2A_x\cup B_y+\mathrm dQ$, with
$Q(\gamma g)=\theta(\gamma)$, vanishes on geometric pairs.
Its mixed edge, evaluated on $(g,\gamma)$ minus $({}^g\gamma,g)$,
is
\[
 \chi(g)^2\theta(\gamma)-\theta({}^g\gamma)
 +2A_x(g)\chi(g)b(\gamma)-2a({}^g\gamma)B_y(g).
\]
On the common kernel the last two terms vanish. Transport the
remaining row by $\rho_{\rm c}(g)^{-1}$ and use the inverse to
compact pullback given by restriction to this kernel.

With $u_0=(1,0)$ the primitive horizontal row in real rectangular
coordinates, observe on the first copy the $f$-row and on the
second the $u_0$-row. Their sum over $G_F$ is
\[
 \chi(g)^2 v+z(g)w+u_0\rho_{\rm c}(g)w'
\]
on a scalar and two columns of length two. If $z_\xi\bmod n=0$
for an odd $n$, then over $K_0$ one has
$z(g)=b_*(\rho_{\rm c}(g)-\chi(g)^2\operatorname{id})$.
Complex conjugation fixes $f$ and belongs to $G_{K_0}$.
Thus $b_*=b_0 u_0$ modulo $n$, and the observations factor through
the three scalars $v-b_0u_0 w$ and the entries of $w'+b_0w$.

Modulo three, Frobenius at two has characteristic discriminant
$-7$, a nonsquare. The prime $k-4=19,23,31,37$, respectively,
divides the minimal discriminant exactly once. By Tate
uniformization after at most unramified quadratic extension,
inertia supplies a nontrivial transvection. Irreducibility gives
a conjugate with a different fixed line, yielding both elementary
subgroups. The determinant is cyclotomic, so the compact image is
$\mathrm{GL}_2(\mathbf F_3)$. Restriction to $F$ preserves this image.
Indeed the abelian quotient leaves the commutator subgroup
$\mathrm{SL}_2(\mathbf F_3)$ in the image, and $\delta\equiv5\bmod8$
excludes both square classes $1,3$, so $\sqrt{-3}\notin F$.

The class in Proposition~\ref{prop:residual-four} remains nonzero
over $F$ by restriction and corestriction, since $[F:\mathbf Q]=4$.
If $z$ vanished on the compact kernel, its cocycle would descend
to the compact image. The central $-1$ acts by $-1$ on the row
module, forcing its first cohomology to vanish. Thus the kernel
gives a nonzero translation, and by irreducibility all nine.
Since $\chi^2=1$ modulo three, the $72$ rows $(1,z,u_0\rho_{\rm c})$
are equidistributed on $G_F$. In particular the five rows
\[
 \begin{pmatrix}
 1&0&0&1&0\\1&1&0&1&0\\1&0&1&1&0\\1&0&0&2&0\\1&0&0&0&1
 \end{pmatrix}
\]
have determinant one, each on a disjoint set of measure $1/144$
in $G_{\mathbf Q(i)}$. The marked comparison is needed separately
to produce the modulus $n$ from a rational slope.

\section{The rational slope of the integral target}\label{sec:marks}

Return to the fixed curve $E=E_k$ of a row in Theorem~\ref{thm:main}.
Write $H=cH_0$ as in \eqref{eq:targettable}. Let
$H_\ell=H^1(\mathbf Q,T_\ell E(1))$ and denote the ordinary compact
integral edge of a symbol class $e$ by $z_{e,\ell}$. We use the following
input from the comparison framework of synthetic arithmetic cohomology (SAC).

\begin{hypothesis}[Compatibility of the three marks]\label{hyp:marks}
Apply the positive sample $(E,1)$ of \cite[Definition 7.14]{SAC3}
to the split mark $b$ and the marks of $\xi,T$.
Use the local criterion \cite[Lemma 24.3]{SAC5}, the strict triangle
\cite[(4.2) and p.~409]{SAC3} and the real comparison of
\cite[\S84.2]{SAC3} with the following normalizations.
Forgetting the lift sends the symbol columns to the ordinary Kummer
edges tensored with $\mathbf Q_\ell$ and kills $b$. The strict kernel
of forgetting is the invariant real-place line modulo global invariants.
With the split column first, both real determinants are the
oriented regulators of Section~\ref{sec:target} times the same nonzero factor.
For these marks and fixed invariant rational Betti lifts assume
the common rational relation statement of \cite[Corollary 86.5]{SAC3}.
\end{hypothesis}

\begin{proposition}\label{prop:den}
Under Hypothesis~\ref{hyp:marks} the number $\rho=HL'_k/\mu_k$ is
rational. Write $\rho=A/n$ in lowest terms with $n>0$. Then
\[
         (n,6)=1,\qquad z_\xi\bmod n=0.
\]
The second assertion means that for every $\ell^e\Vert n$ the
ordinary class vanishes on reduction to $E[\ell^e](1)$.
\end{proposition}
\begin{proof}
The two rational model extensions in Section~\ref{sec:target}
supply the finite conditions in the stated criterion. Choose invariant
Betti lifts by averaging under conjugation. Whenever an extension is
pushed out by an integer to form its mark, use the same integer in all
its realizations and divide back in the rational columns.
Section~\ref{sec:two} gives ordinary finite dimension one at 2.
Good Frobenius excludes global invariants of $V_2E(1)$ and complex
conjugation has a one-dimensional fixed subspace. The strict group at
two thus has dimension two.

There is a nonzero strict relation among the three columns over
$\mathbf Q_2$. By the common relation statement, the kernel at every
prime is obtained from a single rational subspace by extension of scalars,
and each member of that subspace is a real period relation.
The subspace is nonzero. In a nonzero rational relation the coefficient
of $T$ is nonzero, since the determinant for $\xi$ is a nonzero
multiple of $\mu_k>0$. Normalize the coefficient of $T$ to one.
Taking determinants against $b$ gives $-\rho$ for the coefficient
of $\xi$. Hence $\rho\in\mathbf Q$. Forgetting the lift gives
\[
              n z_{T,\ell}=A z_{\xi,\ell}
                 \quad\text{in }H_\ell\otimes\mathbf Q_\ell .
\]
For $\ell=2$ this equality holds after passage to the torsion-free
quotient. Primitivity there rules out an even $n$. At odd primes
Proposition~\ref{prop:residual-four} gives the equality integrally.
Its mod-three test rules out $3\mid n$. At any remaining prime power
of $n$, $A$ is a unit, which proves the reduction assertion.
\end{proof}

\section{Comparison on the same two tables}\label{sec:height}

We specify the use of the height argument of
\cite[\S\S4--7]{Z231}. The transfer to conductor 195 in
\cite[\S5]{Z195} had a different target. Here the modulus is formed
from the denominator of the \emph{integral target slope} itself.
A change to the denominator of $L'_k/\mu_k$ at this stage would lose
the conclusion of Proposition~\ref{prop:den} at divisors of $H$.

\subsection{Basis and tower}
Write $X_0=\log_2 n$, suppose $X_0\ge28300$, and set
\[
 j=\lceil\log_3 n\rceil,\qquad m=3^j n,\qquad L=\lfloor n/4\rfloor,
 \qquad D=\lceil\log_2m\rceil,\quad u=\lceil\log_2D\rceil,\quad t=2^u .
\]
Thus $u\ge16$, $D\le t$ and $D<2X_0+3$. Use the rectangular torus
of the pointed twist of Section~\ref{sec:three}. All four punctures
are on the identity component and form a cyclic group of order four.
Take the horizontal circle at mid-height and a vertical circle in
each of the four gaps, one through $o$. Each complementary rectangle
contains one puncture. Use the horizontal generator and the four
vertical generators obtained by paths in a tree along the horizontal
circle, with a common half-vertical access path. Conjugation fixes
the horizontal circle pointwise, reverses the verticals, and changes
the common path by one vertical loop. The conjugates have word length
at most three.

For a real unit among $x,y,x+y$ the horizontal winding vanishes by
conjugation. The vertical winding jumps by its orders and has mean
zero by integrating the horizontal derivative of the logarithmic
absolute value around the torus. This derivative is locally integrable
at a puncture. The range has length at most two by the peripheral matrix.
Since each gap has positive length, the nonconstant integer row
therefore has entries in $\{-1,0,1\}$. In the notation of
Section~\ref{sec:three}, choose $a_i b_j=\pm1$ (here $i,j$ are loop
indices). Then
\[
                 1,\quad\gamma_1,\ldots,\gamma_5,\quad
                 \gamma_i\gamma_j
\]
form an integral basis. Subtracting $\gamma_i+\gamma_j-1$ from
the last element gives a generator of degree two. In coordinates
by degrees an inverse letter contributes at most one to the last
entry and each cross term contributes at most one. A conjugated
generator thus has last entry bounded by six. For the product column
the $f$-row is bounded by $6+6+2$. This gives the conservative
row-sum bound 122 in either the loop or degree basis for the output
change of Section~\ref{sec:three}. All six nonconstant loops have
nontrivial reduction at three, even when $i=j$.

The low cover at modulus three has degree $729$ and inertia of
order three at each of the four punctures. Riemann--Hurwitz gives
genus $973$ and the pencil $x$ has degree $d_0=1458$.
Complete the modulus-$m$ path cover after adjoining $\sqrt{x-2}$.
There are simple zeros above $2$ on the unramified part, so the
double cover is connected. It is unramified at $o$. Its degree
over the low cover is $h=2(m/3)^6$. For each nonconstant loop take
a separate pencil factor. The two tables $I,J'$ in that factor
are the lifts of $o$ over the identity and the chosen loop at
level three. Each contains $h$ points. The two signs of the last
square root give partners with the same path label.

\subsection{Precise use of the section estimates}
Use the finite section diagrams, pole profiles and entropy of
\cite[Definition 4.2]{Z231}, over $\mathbf Q(i)$ with the indicated
new pointed twist. A wire here is the arithmetic section group for
one chosen profile. Its width is normalized so a unit-width box
of side $S$ at modulus $q$ has capacity $\log_2\min(S,q)$ in bits
relative to zero. Fix all finite data, including a splitting level
for all points and actions, before allowing the section parameter
$K$ to grow through sufficiently divisible integers. Put
\[
 c_0=t^{-2},\quad w=2^{-250}t^{-2},\quad \epsilon=t^{-4},
 \quad\eta_0=\epsilon/20000,\quad M_0=2^{1460}t^{14}.
\]
Use the remaining scales of \cite[\S5]{Z231} unchanged. On the
completed cover use $(x^*\mathcal O(1))^{Kw/d_0}$, of section
dimension $hKw+O_C(1)$, with affine frame and parameter $z=x-1$.
A rate $r$ bounds a norm by $\exp(Kr+o(K))$ with finite data fixed.

\begin{hypothesis}[Common section diagram]\label{hyp:wire}
Use Hypothesis 4.1 of \cite{Z231} for these six independent factors
on one distinguished axis of the saturated site of
\cite[\S30.1]{SAC2}, all other axes at reference width.
In particular the capacity, bounded and integral splitting, exact
finite coefficient and transfer rules of
\cite[\S54]{SAC1} and \cite[\S\S2,9]{SAC2} apply in this one diagram
for every divisor of $m$, including narrow profile inclusions,
global jet kernels and their quotients. Assume the pencil and reading
comparisons of \cite[Corollary 12.3]{SAC3} and
\cite[\S30]{SAC2} and the approximation of the modified local
levels by global tests as in \cite[pp.~209, 212--213]{SAC2} on
the same diagram, including pullbacks. In a single-factor estimate
the other factors are spectators.
\end{hypothesis}

\begin{hypothesis}[Joint interpolation]\label{hyp:tables}
Use Hypothesis 5.1 of \cite{Z231} on the above pairs of tables in
every sector with its embedding $\sigma$. More precisely require
the following estimates.
\begin{enumerate}
\item At depth at most $3w$ the forward Taylor rates are at most
$5w$ at infinity and have common nonnegative finite bounds of sum
at most $3w(\log308+18\log m)$, with natural logarithms.
\item For nonnegative depths summing to $2w$ on each partner pair,
the stack in orthonormal coordinates has an invertible block of
inverse rate $2^{220}w$, up to bounded rank on either side.
\item There is a partition into patches common to the two tables.
For any binary colouring of the patches, the polynomial model has
a test subspace for each colour with rate at most $-20000$ on
all its orthonormal readings on both tables at depth $2w$.
The sum of the two limiting relative codimensions is at most
$1+2\eta_0$.
\item In the same patch write
$\sigma(\gamma_i)=\rho_*\alpha_i$ on $I$ and
$\sigma(\gamma_j)=\rho_*\beta_j$ on $J'$ with the same reference
loop. In integral representatives the inverse-loop column of
$\alpha_i$ has constant one and entries of size $<M_0^r$ in positive
degree $r$. Right multiplication by $\beta_j$ has identity diagonal
blocks, no degree decrease and entries $<M_0^{r-s}$ from degree
$s$ to $r>s$ in absolute value.
\end{enumerate}
\end{hypothesis}

These are transfer hypotheses. The stated application at coincident
endpoints and mixed modulus does not follow just by citing
\cite[Theorem 82.3]{SAC3}, whose approximation uses dyadic scales.
We detail below the checks on the changes of curve and the specific
use of the common diagram.

\subsection{What changes with the curve}
With $\delta=k(k+4)$ as in Section~\ref{sec:three}, the local expansions are
\[
 s^2=1+\frac{2(k+2)z^2}{\delta(1+z)}
         +\frac{z^4}{\delta(1+z)^2},\qquad x-2=-(1-z).
\]
Over completed algebraic closures take open radii $r_2=1/4$ and
$r_p=p^{-v_p(\delta)/2}$ for odd $p$. On each smaller closed disc
the perturbations have norm below one, and below $1/4$ at 2.
Thus one may take both square roots there. Half-integral valuations
are legitimate over $\mathbf C_p$. The initial product of inverse
radii is $4\sqrt\delta\le4\sqrt{1845}<172$. The intermediate path
group is nilpotent. In a tower of prime cyclic steps the loss on
each step of degree $p$ at $p$ is at most a factor $p^3$ in inverse
radius by the unit argument of \cite[p.~90]{SAC3}. The other steps
are free at $p$. This gives sufficient radii $r_p p^{-18v_p(m)}$.
The frame has unit Gauss bound on these discs. This checks the
radii for the finite forward estimate, with room in 308.

Write $Y=\sqrt\delta\,xs$ and
$Y^2=(x^2+(k-2)x+1)(x^2+(k+2)x+1)$.
The positive arc from $0$ to $\infty$ joins adjacent corners, with
midpoint $o$ by inversion. It gives a quarter of the real period.
On $0\le x\le1$ use
$1+(k-2)x\le Y\le 1+(k+3)x$. Consequently
\[
 \frac{8\log(k+4)}{k+3}\le\Omega^+=8\int_0^1\frac{dx}{Y}
 \le \frac{8\log(k-1)}{k-2}.
\]
In particular $0.68<\Omega^+<1.18$ for these four curves.
The two closest negative roots to zero have absolute values below
$1/20$. On the interval between them the distances to the other
two roots are between $20$ and $44$. The arcsine integral gives
$2\pi/44<\Omega^-<2\pi/20$, and the aspect ratio is between
$2^{-6}$ and $2^6$. In the flat coordinate $dx/(\Omega^+Y)$
the spherical speed of $x$ is bounded by $\Omega^+(k+4)/2<27$.
For $|z|\le3/8$ use $|x+1/x-2|\le9/40$ to obtain $|Y|>2$.
The radial length is less than $3/(8\cdot0.68\cdot2)<1$.
The bounds $2^8,2^{20}$ on the first two flat derivatives follow
from $|x|\le11/8$ and $x''=(\Omega^+)^2(Y^2)'/2$.

Thus the graph, disc and derivative bounds used in
\cite[Appendix A]{Z231} are available without a lower bound of one
on the real period. Apart from the partner branch at $z=1$, the finite
branch values and finite punctures in this coordinate are at or to the
left of $-1$. The same 72-step Harnack comparison applies to the
partner path. In its positivity check between scaled radii $1/2$ and
1, subtract the logarithmic singularity first. The maximum principle
on the regular part gives the boundary upper bound plus $\log 2$ for
the full potential there. The factor remains $3^{72}<2^{115}$.
These estimates address the dependence on $k$. They do not supply
the simultaneous subspaces of Hypothesis~\ref{hyp:tables}.

\subsection{The two entropy inequalities}
The following argument spells out the use of
\cite[Sections 4--7]{Z231}. At modulus $m$ start with seven scalar
coordinates in a section of width one. Include them into the
duration-144 section with archimedean pole zero and finite mass
144 over 2. Apply the sector action on the path algebra, then the
output change in Section~\ref{sec:three}. Require the output
coordinates to lie in boxes of side $L$ both on the long slots and
on restriction to duration one. Write $\mathcal E$ for the capacity
of this constrained image in bits. Inverting on the short slots
recovers the input. All costs use capacity relative to the zero section
as in \cite[Definition 2.3]{SAC2}. In particular one may set an
observation to zero at cost at most the capacity of its image.
These boxes consist of label classes. A constant label represents
zero, so reflection in the midpoint represents negation. Reduction
to a divisor $q\ge L$ has trivial zero fibre on a box of side $L$.

\begin{proposition}\label{prop:contradiction}
With the preceding hypotheses and $X_0\ge28300$ one has
\[
 X_0-8<7\log_2 L-\mathcal E\le6(2920+112u)+12 .
\]
\end{proposition}
\begin{proof}
\emph{Upper bound on capacity.}
Take two copies. Set the augmentation and windings of the first
short output to zero at cost $4\log_2 L$. They are a stable quotient,
so the first input now satisfies the restriction of
Section~\ref{sec:three}. Read the sum of the indicated rows on the long
slots. Project to the five groups of sectors, each of width
$144/144=1$. The reading of the five scalars is injective there modulo
three. Each constant row vanishing on its group lowers the pole of
its scalar section by mass one, leaving zero width. The five rows
are independent. Exactness on the coefficient filtration gives
injectivity modulo $3^j$.

An integer lift of the sum has radius at most $2(L-1)$.
Use \cite[Lemma 9.13]{SAC2} with splitting modulus $n$,
taking the first pole decrement on the complementary sectors.
The projected component of width five can be kept at radius
strictly below $n$ at cost at most
$5\log_2(n/(n-2(L-1)))\le5$. Its reduction modulo $n$ can now
be killed at cost $3X_0$ by the three-scalar factorization.
The ball law forces the integer component to vanish. This is
the step allowing passage to $3^j$. Injectivity kills the five
scalar inputs modulo $3^j$. Stability of the zero space on the
first copy and of the compact kernel on the second gives zero on
the five short outputs at that modulus. As $L<3^j$, they vanish
modulo $m$. The remaining five short outputs cost $5\log_2L$.
Thus $2\mathcal E\le9\log_2L+3X_0+5$. The first inequality follows
from $n/L\le67/16<2^{11/5}$.

\emph{Lower bound on capacity.}
For precision we track the losses of the two prescriptions.
Put
\[
 \kappa=(23+54\log m)w,\quad a_*=2(5+2^{220})w,\qquad
 S=\left\lfloor L/(M_0^2 t^{84})\right\rfloor .
\]
By the global reading argument of \cite[\S5]{Z231}, on either
table the jet map at depth $w$ is injective with cokernel length
at most $\kappa$. Simultaneous vanishing leaves a degree-zero
line bundle with bounded section dimension. Each block has limiting
fraction $1/h$, so the excess after summing the blocks is bounded by
$5w+3w(\log308+18\log m)$. Locally the reconstruction rate is at most
$(5+2^{220})w$. Select one point in each partner pair. Intersecting
two selections that differ away from the desired pair isolates
a singleton. The resulting local projectors (masks) on subsets
of a table cost pole increase $a_*$ by \cite[Proposition 30.6]{SAC2}.
For the same union of patches the difference of masks on the two
tables has image length at most $\epsilon$ through duration 200.
Indeed the single-table alternative in \cite[Lemma 30.8]{SAC2}
applies to the two partitions into individual points, with
\[
 \frac{200+2a_*}{20000}+\frac12<1,\qquad
 2\eta_0(200+a_*)<\epsilon.
\]
The sector weights sum to one. Here $D\kappa<55\cdot2^{-250}$
since $D\le t$ and $\log m\le D$, while $a_*<c_0$.
Only the local pole estimate is compared with $c_0$.

Take a constant input of width one and side $\lfloor L/2\rfloor$
and six inputs of width $1-8c_0$ and side $S$ at pole $-8c_0$.
These sides are positive since $\log_2 L>X_0-3$,
$\log_2(M_0^2t^{84})=2920+112u$ and $X_0>2^{u-2}-3/2$.
For each nonconstant column prescribe first multiplication of its
input by $\gamma_i^{-1}$ in the jets of $I$, then right multiplication
of the intermediate vector by $\gamma_j$ in the jets of $J'$.
Global existence costs at most $2\cdot7^2D\kappa$ bits.
The constant vector and the sum of final vectors give the raw input
to the encoding above. If the encoded sum vanishes, reduce first
modulo three. The table labels are constant at that level on each
table. The two injections now give the chosen basis columns, so their
coefficients vanish at three, including the narrower inputs. The
intermediate and final vectors vanish as well. At each $3\mid q\mid m$
apply the coefficient sequence
\[
 0\longrightarrow\mathbf Z/(q/3)\xrightarrow{\ \cdot3\ }
 \mathbf Z/q\longrightarrow\mathbf Z/3\longrightarrow0
\]
to all these sections and jet quotients on the \emph{same} tables.
This divides the entire system by three. Induction gives zero
modulo $3^j$ and the sides recover zero modulo $m$.

It remains to enforce the box bounds. In one patch let
$P(v)=\sigma^{-1}(v\rho_*^{-1})$, $P^{-1}(v)=\sigma(v)\rho_*$,
$a_i=\alpha_i^{-1}$ and $b_j(v)=v\beta_j$. Subscripts $I,J'$
on matrices denote their implementations by local masks. With
$\tau$ the pole increase, the encoded operator before the fixed
output change is
\[
 b_{J'}P^{-1}_{J'}P_I a_I
 =\tau_{2a_*} b_{J'}a_I+
 b_{J'}P^{-1}_{J'}(P_I-P_{J'})a_I .
\]
This uses only multiplication of masks on one table at a time.
Each of the $D$ bits of an entry of $P$ selects a union of patches.
Thus removing the error on all columns costs at most
$7^3D^2\epsilon\le343/t^2$ bits. Total pole increase $4a_*$
fits the allowance $8c_0$.

For the remaining relative operations use the bounded splitting
argument of \cite[\S6]{Z231}. We recall its constants because
a bound with an unspecified multiplicative constant would change
the final test. For one mask take auxiliary width $256t^5$.
Shortening the depth fraction by $2/t^5$ absorbs the slot duration,
since $(144+c_0)/(256t^5)<2/t^5$. The two-cut construction of
\cite[pp.~212--213]{SAC2} thus has ambiguity length at most
$2(144+c_0)/t^5$ after restoring the depths. Approximate the
cuts by global tests at fixed modulus as in Hypothesis~\ref{hyp:wire}.
For a splitting of side $S'$ into side $t^{10}S'$, omitting an
end interval of size at most $S'-1$ in each bin, including a
possible short final bin, loses fraction at most $2t^{-10}$.
When the side exceeds the modulus the bound is automatic.
Using \cite[Proposition 54.12]{SAC1} for two splittings and charging
the ambiguity gives cost at most $3072t^{-5}+290t^{-4}<t^{-3}$,
with side factor $t^{20}$. An ordinary change of representative
uses one splitting and factor $t^{10}$.

Along a route of degrees $0,i,r$, the coefficient bounds multiply
to $M_0^i M_0^{r-i}=M_0^r$ with $r\le2$.
Use positive and negative binary expansions. Each layer sums at
most seven terms and there are at most four further ordinary
splittings, including the shortening. By the row bound, the
six columns together have side at most
$6\cdot14^2\cdot122 M_0^2 t^{80} S\le L/2$ at both durations.
The constant fits the remaining side. The operation count is at most
$4(1460+14u)\cdot7\cdot56+4\cdot49<2^{26}u$.
The total cost is below
\[
             5390\cdot2^{-250}+343/t^2+2^{26}u/t^3<1.
\]
The zero-fibre argument therefore gives
$\mathcal E\ge\log_2\lfloor L/2\rfloor+6(1-8c_0)\log_2 S-1$.
Each floor costs at most one bit and $48c_0D<1$.
This proves the asserted upper bound on the loss.
\end{proof}

For $u=16$ the two bounds require a loss greater than $28292$
and at most $28284$. For $u\ge17$ use $X_0>2^{u-2}-3/2$.
At 17 this already contradicts the upper bound, and its lower
bound increases by more than 672 at each step. Thus $n<2^{28300}$.

\section{The real enclosures and the integer test}\label{sec:real}

We give truncation and rounding details. None of the estimates in this
section up to the final integer test uses Hypotheses~\ref{hyp:marks}--\ref{hyp:tables}.

\begin{proposition}\label{prop:interval}
For the data in Theorem~\ref{thm:main},
$|L'_k/(d_k\mu_k)-1|<10^{-P}$ with $P$ as in the table below.
\[
\begin{array}{r|rr|rr|rr}
 k&P&C&M&J&b&P-b\\\hline
 23&8600&8& 5338938&2491&8526&74\\
 27&8600&8& 8710898&2491&8527&73\\
 35&8560&1&21440672&19838&8529&31\\
 41&8560&1&11529777&19838&8528&32
\end{array}
\]
Here $b$ is the number of decimal digits in $2^{28300}\cdot163H_0d_k$.
\end{proposition}

\begin{proof}
For $k>4$ expand the logarithm uniformly and take the constant term.
Odd powers vanish, and the $2j$-th moment of $x+1/x+y+1/y$
is $\binom{2j}{j}^2$ by Vandermonde's identity. With $r=16/k^2$ and
$B=P+1$ we get
\[
 \left|\mu_k-\log k+\sum_{j=1}^B
 \frac{\binom{2j}{j}^2}{2j k^{2j}}\right|
 \le \frac{r^{B+1}}{2(B+1)(1-r)}.
\]
For the derivative use the completed Mellin integral at zero.
The residue of $\Gamma(s)$ there is one and $L(E,0)=0$. If
$F(t)=f(it/(2\pi))$ and $a=4\pi^2/N$, Fricke gives
$F(t)=a\,t^{-2}F(a/t)$ with the positive sign in these cases.
Split $\int_0^\infty F(t)\,dt/t$ at $C$, inverting the lower part.
With $\beta=a/C$, $q=e^{-\beta}$, this gives
\[
 L'_k=\frac{N}{4\pi^2}\sum_{j\ge1}\frac{a_j(1+j\beta)q^j}{j^2}
       +\sum_{j\ge1}a_j E_1(Cj),\qquad E_1(z)=\int_z^\infty e^{-t}\frac{dt}{t}.
\]
Indeed $a^{-1}\int_\beta^\infty t e^{-jt}\,dt$
gives the first kernel. The Hasse bound and Euler factors give
$|a_j|\le \tau(j)\sqrt{j}\le2j$. Thus the two tails beyond
$M$ and $J$, respectively, are bounded by
\[
 \frac{N}{2\pi^2}\left(\beta+\frac1{M+1}\right)
              \frac{q^{M+1}}{1-q},\qquad
 \frac{2e^{-C(J+1)}}{C(1-e^{-C})}.
\]

The calculation in \texttt{replay/extend\_interval.py} and
\texttt{replay/many\_interval.py} uses PARI/GP for the Euler coefficients
of the integral model in Section~\ref{sec:target}. It checks conductor,
sign, all composite recurrences, all coefficient bounds and the point
counts at primes through 127. The large-prime traces in the long
runs use PARI's elliptic curve implementation. Real operations use
Arb balls via python-flint. In the second sum use
\[
 E_1(z)=z\,{}_2F_2(1,1;2,2;-z)-\log z-\gamma
\]
with extra working precision increasing with $z$. The two curves in
each pair share these evaluations. Serialized balls retain their radii.

For the first sum put $Q=10^{P+28}$ and $R=\lfloor\sqrt M\rfloor+1$.
For each $1\le h\le R$ take integers $u_h,v_h$ within two of
$Qq^h,Q\beta q^h$ respectively, verified with balls. For $j=lR+h$ use
\[
 \left\lfloor \frac{a_j(u_h+jv_h)}{j^2}\right\rfloor
\]
inside block $l$ and combine the blocks by Horner evaluation at $q^R$.
Before the factor $q^{lR}$ the scaled error per term is at most
$1+2j(2+2j)/j^2\le9$. Add radius $9M$ before division by $Q$ and
multiplication by $N/(4\pi^2)$. With the displayed tails included,
upper bounds for the absolute relative errors are, in table order,
\[
       9\cdot10^{-8621},\quad 2\cdot10^{-8620},\quad
       3\cdot10^{-8580},\quad 2\cdot10^{-8580}.
\]
The assertions in the programs test the unrounded enclosures against
$10^{-P}$. The transcripts are included with the code.
\end{proof}

\paragraph{Independent short check.}
For $l=160$ average $\log P_k$ on a pair of $l$-th roots of unity.
All powers of degree below $l$ have the same constant term on this
grid and on the continuous torus. The error is at most
$2(4/k)^l/(l(1-4/k))$. For fixed $x$ the product over $y$ is
$U_l-2(-1)^l$ with $U_0=2$, $U_1=k+x+1/x$,
$U_{j+1}=U_1U_j-U_{j-1}$. This follows by writing $U_1=r+r^{-1}$
and factoring $U_1+y+y^{-1}$. The script
\texttt{replay/grid\_check.py} compares the grid to the Mellin
formula with $C=1/32$, $M=\lceil N/4\rceil$, $J=9216$, direct
point counts and the upper incomplete gamma function. It obtains
a relative error below $10^{-110}$ for each row. This checks the
implementation at low precision and shares the functional equation
and ball arithmetic with the long calculation.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Propositions~\ref{prop:den} and~\ref{prop:contradiction} and
the contradiction following the latter, $n<2^{28300}$.
Now $0<H\le163 H_0$. Proposition~\ref{prop:interval} gives
\[
 |A-nHd_k|<2^{28300}\cdot163H_0d_k\,10^{-P}<10^{b-P}<1 .
\]
The difference is an integer. Thus $A=nHd_k$, which gives
$L'_k=d_k\mu_k$ after cancelling the nonzero $H$.
\end{proof}

\end{document}